\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Two isometries and exponential growth in Mazur's rotation problem},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\K}{\mathbb K}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\W}{\mathcal W}
\newcommand{\orb}{\mathcal O}
\DeclareMathOperator{\Iso}{Iso}
\DeclareMathOperator{\diag}{diag}

\begin{document}
\title[Two isometries and exponential growth]{Two isometries and exponential growth in Mazur's rotation problem}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 27, 2026}
\thanks{\textbf{AI disclosure.} OpenAI Codex generated this entire paper under the contributor's supervision, including the mathematical arguments, all proofs and the \LaTeX{} source.
It also carried out the literature search and proof checks.
The spectral argument and the final example draw on earlier project notes that include suggestions by Claude.}

\begin{abstract}
    Suppose that a group of surjective linear isometries of a real or complex Banach space has a comeagre orbit on the unit sphere.
    Unless the norm comes from an inner product, two members of the group generate a semigroup of exponential growth and a subgroup which is not quasi-Hermitian.
    For a closed group on a separable space the two isometries can be chosen in any strong neighbourhood of the identity.
    We obtain lower bounds for the number of distinct products of each exact length by rotating two vectors and counting images of a functional.
    On $L^p[0,1]$ we prove a sharp bound depending on $p$ which forces a free semigroup at the maximal amplification.
    Every almost transitive subgroup on this space for $1\le p<\infty$, $p\ne2$, separates all positive words up to any prescribed length with a suitable choice of generators.
\end{abstract}

\maketitle

\section{Introduction}

Mazur's rotation problem asks whether a separable real Banach space whose linear isometries act transitively on the unit sphere must be a Hilbert space.
See the survey of Cabello Sánchez, Ferenczi and Randrianantoanina \cite{CaFeRa2022}.
We study the restrictions that a failure of the parallelogram law imposes on the multiplication of isometries.
Two isometries suffice to detect a restriction on growth.

Let $X$ be a nonzero Banach space over $\K=\R$ or $\C$, and let $G$ be a subgroup of the group $\Iso(X)$ of surjective linear isometries.
Call the norm Hilbertian if it is induced by an inner product over $\K$.
We use the norm topology on $S_X$ and the strong operator topology on $\Iso(X)$.
An action is almost transitive if every orbit on $S_X$ is dense.
For $S,T\in G$ put
$$
    \W_n(S,T)=\{U_1\cdots U_n:U_i\in\{S,T\}\},\qquad \W_0(S,T)=\{I\}.
$$
The cardinality counts distinct operators at length exactly $n$.
All statements about group algebras refer to the discrete group, even when the generators are chosen near the identity.

\begin{theorem}\label{th:main}
    Suppose that $G$ has a comeagre orbit $\orb$ on $S_X$ and that the norm is not Hilbertian.
    Then there are $S,T\in G$ and $a>1$ such that
    \begin{equation}\label{eq:growth}
        |\W_n(S,T)|\ge a^{2n}\qquad(n\ge1)
    \end{equation}
    and the subgroup $\langle S,T\rangle$ is not quasi-Hermitian.

    If $X$ is separable and $G$ is closed, it suffices to assume that $\orb$ is nonmeagre.
    In this case $S,T$ can be chosen in any prescribed strong neighbourhood of the identity in $G$.
\end{theorem}

A discrete group is quasi-Hermitian if every finitely supported self-adjoint element has real spectrum in its complex $\ell^1$ algebra.
We exhibit a spectral discrepancy for an element supported on at most four group elements, using a spectral characterization of Samei and Wiersma \cite{SaWi2019}.
The stronger Hermitian property tests all self-adjoint elements of $\ell^1$.
Omland \cite{Om2026} classifies discrete groups with this stronger property.
We draw no conclusion about nonamenability.

\begin{corollary}\label{cor:mazur}
    Suppose that a group acts transitively by linear isometries on $S_X$.
    If for every pair either the positive semigroup has subexponential growth or the generated subgroup is quasi-Hermitian, then the norm is Hilbertian.
    For a separable space and the full isometry group it is enough to test pairs in one strong neighbourhood of the identity.
\end{corollary}

The corollary follows immediately from Theorem~\ref{th:main}.
The converse fails even when both generators fix a prescribed finite-dimensional subspace.
On its orthogonal complement in a separable infinite-dimensional Hilbert space take the two left translations of the free group on two generators.
They have $2^n$ distinct positive products of length $n$, and the free group is not quasi-Hermitian by \cite[Corollary~4.8]{SaWi2019}.

The geometry behind the argument is elementary.
We look for nonzero vectors $x,y$, a rotation through an angle of magnitude $\theta$, and two isometries satisfying
\begin{equation}\label{eq:return}
    S(cx+sy)=r x,\qquad T(-sx+cy)=t y,\qquad
    c=\cos\theta,\quad s=\sin\theta,\quad r,t>1.
\end{equation}
In a Hilbert space the rotation preserves the sum of the squared norms, making \eqref{eq:return} impossible.
In the opposite direction we use asymmetry of Birkhoff--James orthogonality.
We can even take $r=t=a>1$, so that the rotation followed by the two isometries has an eigenvalue greater than one.
Balancing the two factors gives a locally invertible change of directions on an open part of the product of spheres.
This lets us arrange all four normalized directions in a single large orbit.
The two isometries can be chosen independently.
The criteria in \cite[Theorems A and B]{Xi2026GR} concern simultaneous control of two vectors by one isometry.

For a solution of \eqref{eq:return} we may take $a=\min(r,t)$ in \eqref{eq:growth}.
Section~\ref{sec:count} gives orbital estimates and a quantitative version for approximate solutions.
Section~\ref{sec:spectrum} proves the spectral obstruction.
On $L^p[0,1]$ we prove the following stronger estimate.

\begin{theorem}\label{th:lp}
    Let $1\le p<\infty$, $p\ne2$, and let $X=L^p[0,1]$ over either scalar field.
    Suppose that \eqref{eq:return} holds with $x,y\ne0$.
    Set $\delta_p=|1/p-1/2|$ and $a=\min(r,t)$.
    Then
    $$
        |\W_n(S,T)|\ge a^{n/\delta_p}\quad(n\ge1),\qquad
        a\le 2^{\delta_p}.
    $$
    At $a=2^{\delta_p}$ the two generators freely generate a positive semigroup.
    Equality is attainable with both isometries in any prescribed strong neighbourhood of the identity.
\end{theorem}

Li, Zhao and Li \cite[Theorem~8.1]{LiZhLi2026} estimate the amplification of a scalar matrix on pairs of $L^p$ functions.
The question here is how many different operators remain after repeated rotations and coordinatewise isometries.
We collect terms representing the same operator before interpolating.
The proof works with any finite number of coordinates.
Corollary~\ref{cor:free} shows that even almost transitivity suffices to rule out every nontrivial positive word identity on these $L^p$ spaces.

\section{Four directions on the sphere}\label{sec:geometry}

We use real two-dimensional rotations also when $X$ is complex.
The real and complex norms have the same parallelogram identity.
The real version of James's theorem on symmetry of Birkhoff--James orthogonality therefore suffices.

\begin{lemma}\label{lem:signs}
    Let $X$ have real dimension at least three and a non-Hilbertian norm.
    There are real-linearly independent unit vectors $u,v$ and real norm-one functionals $f,g$ on the underlying real space such that
    \begin{equation}\label{eq:signs}
        f(u)=g(v)=1,\qquad \alpha=f(v)>0,\qquad \beta=-g(u)>0.
    \end{equation}
    Moreover the vectors may be chosen so that the two strict signs hold for every choice of norming functionals throughout a relatively open neighbourhood of $(u,v)$ in $S_X^2$.
\end{lemma}

\begin{proof}
    By James's theorem \cite[Theorem~1]{Ja1947}, in the form recalled in \cite[pp.~2--3]{GuKuSiZh2024}, there are unit vectors $u,v_0$ with
    $$
        \|u+\tau v_0\|\ge1\quad(\tau\in\R),\qquad
        \|v_0+\tau_0 u\|<1
    $$
    for some $\tau_0>0$, changing the sign of $v_0$ if necessary.
    On their real span the functional taking $u$ to $1$ and $v_0$ to $0$ has norm one.
    Extend it to $f$ by Hahn--Banach.
    For small $h>0$ put $v=(v_0+hu)/\|v_0+hu\|$.
    Then $f(v)>0$ and $\|v+\tau_0u\|<1$.
    Every norming functional $g$ of $v$ satisfies $g(u)<0$.

    To make both signs stable put $u'=(u+\epsilon v)/\|u+\epsilon v\|$ for small $\epsilon>0$.
    Since $\|u+\epsilon v\|\ge1+\epsilon f(v)>1$, we have
    $$
        \left\|u'-\frac{\epsilon}{\|u+\epsilon v\|}v\right\|<1,
        \qquad \|v+\tau_0u'\|<1.
    $$
    Keeping both scalar coefficients fixed, these strict inequalities persist in a neighbourhood and give the claimed signs.
\end{proof}

For a pair as in \eqref{eq:signs} put $k=(\beta/\alpha)^{1/2}$, $x=u$ and $y=kv$.
For $0<\theta<\pi/2$ we have
\begin{equation}\label{eq:angle}
    \min\left\{\frac{\|cx+sy\|}{\|x\|},
               \frac{\|-sx+cy\|}{\|y\|}\right\}
    \ge c+s\sqrt{\alpha\beta}.
\end{equation}
Indeed, use $f$ on the first vector and $g$ on the second.
The right side exceeds one whenever $\tan(\theta/2)<\sqrt{\alpha\beta}$.
Its maximum is $\sqrt{1+\alpha\beta}$.

We next balance the two ratios.
In doing so we need to preserve the freedom to choose all four directions in a comeagre set.

\begin{lemma}\label{lem:balance}
    Under the assumptions of Lemma~\ref{lem:signs} there are a nonempty open set $D\subset S_X^2$ and $0<h<1$ with the following property.
    For every sufficiently small $\theta>0$ and every $(u,v)\in D$ there is a unique $k\in(h,1/h)$ such that
    \begin{equation}\label{eq:equal}
        A(k)=\|cu+skv\|=\|cv-(s/k)u\|=B(k).
    \end{equation}
    The common value $a$ exceeds one, and $h$ is independent of $\theta$.
    For fixed $\theta$ the map
    $$
        \Phi_\theta(u,v)=(w,z)
        =\big((cu+skv)/a,(cv-(s/k)u)/a\big)
    $$
    is a homeomorphism of $D$ onto an open subset of $S_X^2$.
    These maps converge uniformly to the identity on $D$ as $\theta\downarrow0$.
\end{lemma}

\begin{proof}
    Take a rectangle $P\times Q$ around the pair at the end of Lemma~\ref{lem:signs}.
    Shrinking it, we can ensure that $\alpha,\beta\ge m$ for some $0<m<1$ for every pair in the rectangle and every choice of real norming functionals.
    Indeed the two norm inequalities in that proof have a uniform strict margin on a small rectangle.
    Choose $h<\sqrt m$ positive.
    Take a smaller open rectangle $D$ whose two factors have positive distance from the respective complements of $P,Q$.

    For $k\in[h,1/h]$ the support estimates give
    $$
        c+skm\le A(k)\le c+sk,\qquad
        c+sm/k\le B(k)\le c+s/k .
    $$
    Thus $A(h)<B(h)$ and $A(1/h)>B(1/h)$.
    Both lower bounds exceed one if $\tan(\theta/2)<hm$.
    The normalized vectors in these two norms lie in $P,Q$ respectively for small $\theta$, uniformly on $D$ and in $k$.
    A norming functional at the first vector takes value at least $m$ on $v$, and one at the second takes value at most $-m$ on $u$.
    Evaluating increments with these functionals shows that $A$ is strictly increasing and $B$ strictly decreasing.
    Thus the root is unique and continuous in the pair, since the strict inequalities on either side of the root persist under small perturbations.
    Uniform convergence of $\Phi_\theta$ follows from the bounds on $k$.

    To see openness, fix an image point $(w,z)$ and consider
    $$
        C(l)=\|cw-slz\|,\qquad E(l)=\|cz+(s/l)w\|,\qquad h\le l\le1/h.
    $$
    At $l=k$ the vectors inside the norms are $u/a,v/a$.
    For sufficiently small $\theta$, both $(w,z)$ and the pair of normalized vectors in $C(l),E(l)$ lie in $P\times Q$ for all such $l$.
    This follows from uniform closeness to $(u,v)$ and remains true near $(w,z)$.
    The same support estimates now make $C$ strictly decreasing and $E$ strictly increasing.
    For instance, for $l_1<l_2$ a norming functional at $cw-sl_2z$ gives $C(l_1)\ge C(l_2)+sm(l_2-l_1)$.
    The strict endpoint inequalities about the root $k$ persist near $(w,z)$.
    Thus there is a unique continuous choice of root $l$ there.
    Normalizing the two vectors at that root recovers a pair in $D$ by continuity.
    Indeed, writing $(w',z')$ for a nearby point and $b$ for its common inverse norm, the recovered pair is
    $$
        u'=(cw'-slz')/b,\qquad v'=(cz'+(s/l)w')/b.
    $$
    Then $cu'+slv'=w'/b$ and $cv'-(s/l)u'=z'/b$, so $l$ is its forward root and $\Phi_\theta(u',v')=(w',z')$.
    This proves openness, and uniqueness of the inverse root proves injectivity.
\end{proof}

The small angle is used in the inverse calculation.
For instance, on a copy of $\ell_4^2$ in $L^4[0,1]$, take
$$
    u=17^{-1/4}(2,1),\qquad v=17^{-1/4}(1,-2),\qquad
    c=12/13,\quad s=5/13.
$$
At $k=1$ the two norms in \eqref{eq:equal} coincide and exceed one.
The direction $z$ is now a positive multiple of $(2,-29)$.
The functional $(8,1)$, proportional to the norming functional at $u$, is positive on $v$ and negative on $z$.
Since $cw-sz=u/a$, this gives $C'(1)>0$ in the notation of the proof.
Thus the decreasing behaviour of $C$ used there need not persist for larger angles.

\begin{proposition}\label{prop:four}
    Under the hypotheses of Theorem~\ref{th:main} there is a solution of \eqref{eq:return} with $r=t>1$ for every sufficiently small $\theta>0$.
    In the separable closed-group case both isometries may simultaneously be required to lie in the prescribed neighbourhood.
\end{proposition}

\begin{proof}
    First consider the case of a separable space, a closed group and a nonmeagre orbit.
    A non-Hilbertian norm requires real dimension at least two.
    The group $G$ is Polish in the strong topology.
    Indeed one may record each isometry and its inverse on a countable dense set, obtaining a closed subspace of a countable product of copies of $X$.
    Inversion is strongly continuous on surjective isometries.
    The orbit is analytic and has the Baire property by \cite[Theorem~2.9]{Me2016Po}.
    It is therefore comeagre in some open ball on the sphere centred at a point of the orbit.
    By isometric invariance this holds with the same radius around every orbit point.
    Its closure is consequently open as well as closed, and the sphere is connected.
    The balls in question now cover the sphere and admit a countable subcover.
    Thus $\orb$ is comeagre.

    We now work in either case with a comeagre orbit.
    In finite dimension the compact closure of a group with a dense orbit acts transitively on the sphere.
    Averaging an inner product over that group gives an invariant inner product with constant norm on $S_X$.
    Rescaling yields the given norm, so we may assume infinite dimension.

    For fixed sufficiently small $\theta>0$ take $D$ and $\Phi_\theta$ from Lemma~\ref{lem:balance}.
    Since $\orb^2$ is comeagre in $S_X^2$ and $\Phi_\theta$ is an open homeomorphism onto its image, the set
    $$
        D\cap\orb^2\cap\Phi_\theta^{-1}(\orb^2)
    $$
    is comeagre in $D$ and hence dense there.
    Choose $(u,v)$ in this set and write $(w,z)=\Phi_\theta(u,v)$.
    Map $w$ to $u$ and $z$ to $v$ by elements $S,T$ of $G$.
    Taking $x=u$, $y=kv$ and $r=t=a$ gives \eqref{eq:return}.

    For the local assertion let $U$ be the given neighbourhood and choose an open identity neighbourhood $V$ with $VV^{-1}\subset U$.
    Fix $(u_0,v_0)\in D\cap\orb^2$.
    By the Effros theorem \cite[Theorem~5.62]{Me2016Po}, $Vu_0$ and $Vv_0$ contain relative neighbourhoods in $\orb$ of $u_0$ and $v_0$.
    By uniform convergence to the identity, for every sufficiently small positive $\theta$ we may take $(u,v)$ in the dense set above so close to $(u_0,v_0)$ that $u,w\in Vu_0$ and $v,z\in Vv_0$.
    The required isometries can be taken in $VV^{-1}$.
\end{proof}

\begin{remark}\label{rem:quant}
    Allowing different factors gives additional quantitative information without the neighbourhood requirement.
    For fixed $\theta$ the four linear maps from $X^2$ giving $x,y,cx+sy,-sx+cy$ are continuous open surjections.
    The cone of nonzero vectors with direction in $\orb$ is comeagre by polar coordinates, so all four directions belong to $\orb$ for a comeagre set of pairs.
    Thus each pair in \eqref{eq:signs} gives solutions with $\min(r,t)$ arbitrarily close to or above $\sqrt{1+\alpha\beta}$ by taking the maximizing angle in \eqref{eq:angle} and perturbing the input pair.
    For a transitive group the unperturbed pair itself works.
    There is also a bound using the James constant
    $$
        J(X)=\sup_{u,v\in S_X}\min\{\|u+v\|,\|u-v\|\}.
    $$
    If $J(X)>\sqrt2$, taking $\theta=\pi/4$ shows that every $1<a<J(X)/\sqrt2$ is exceeded by both ratios for some solution.
\end{remark}

\section{Counting distinct products}\label{sec:count}

The next argument counts each image of a functional only once, even when several words reach it.
We include errors to distinguish the consequences of almost transitivity from those of a comeagre orbit.

Let $d\ge2$ and let $U_1,\ldots,U_d$ be surjective linear isometries of $X$.
Write $\W_n$ for their distinct products of length $n$.
Let $R$ be a contraction on $\ell_2^d(\K)$ and let $x_1,\ldots,x_d\in X$ be not all zero.
Write $x=(x_i)_{i=1}^d$ and fix $r_i\ge a>1$.
For $f\in X^*$ set $F(f)=(f(x_i))_{i=1}^d$ and put
\begin{equation}\label{eq:error}
    \begin{split}
        M&=\sup_{\|f\|\le1}\|F(f)\|_2,\qquad
        e_i=r_i x_i-U_i(Rx)_i,\\
        \varepsilon&=M^{-1}\sup_{\|f\|\le1}
                  \left(\sum_i|f(e_i)|^2\right)^{1/2}.
    \end{split}
\end{equation}
Here $M>0$ and the supremum is attained by a norm-one functional, by weak-star compactness.

\begin{proposition}\label{prop:count}
    For every $f\in S_{X^*}$ and every $n\ge1$ we have
    \begin{equation}\label{eq:finite}
        |\W_n|\ \ge\ |\{f\circ H:H\in\W_n\}|
        \ \ge\ \frac{\|F(f)\|_2^2}{M^2}
        \left(\frac{a^n}{1+\varepsilon\sum_{j=0}^{n-1}a^j}\right)^2 .
    \end{equation}
    In particular, if all $e_i$ vanish, one functional gives the lower bound $a^{2n}$ simultaneously at all lengths.
\end{proposition}

\begin{proof}
    For a finite subset $D$ of the dual sphere put
    $$
        D'=\{\ell\circ U_i:\ell\in D,\ 1\le i\le d\},\qquad
        B(D)=\left(\sum_{\ell\in D}\|F(\ell)\|_2^2\right)^{1/2}.
    $$
    Since $U_i$ is onto, the map $\ell\mapsto\ell\circ U_i$ is injective for each fixed $i$.
    Consequently
    $$
        \sum_{\ell\in D}\sum_i |(RF(\ell\circ U_i))_i|^2
        \le \sum_{h\in D'}\sum_i |(RF(h))_i|^2
        \le B(D')^2.
    $$
    When two images coincide for different letters, they use different coordinates at that image.
    Applying the triangle inequality to
    $$
        r_i\ell(x_i)=(RF(\ell\circ U_i))_i+\ell(e_i)
    $$
    gives $aB(D)\le B(D')+\varepsilon M\sqrt{|D|}$.

    Start with $D_0=\{f\}$ and take $D_{j+1}=D_j'$.
    The cardinalities are nondecreasing by injectivity for a single letter.
    Iterating up to level $n$ gives
    $$
        a^n\|F(f)\|_2
        \le B(D_n)+\varepsilon M\sqrt{|D_n|}\sum_{j=0}^{n-1}a^j.
    $$
    Since $B(D_n)\le M\sqrt{|D_n|}$, this proves \eqref{eq:finite}.
\end{proof}

Applying the proposition with the rotation in \eqref{eq:return} proves \eqref{eq:growth}.
The same rate can be seen at a prescribed point of the large orbit.

\begin{corollary}\label{cor:orbits}
    Under the assumptions of Theorem~\ref{th:main}, fix $v\in\orb$ and $0<\tau<1$.
    The pair in that theorem may be chosen so that for all $n\ge1$,
    $$
        |\W_n v|=|\W_n^{-1}v|=|\W_n|\ge a^{2n},
        \qquad
        |\{f\circ H:H\in\W_n\}|\ge(1-\tau)a^{2n}
    $$
    for every $f\in S_{X^*}$ with $f(v)=1$.
    Here $\W_n^{-1}=\{H^{-1}:H\in\W_n\}$.
    The neighbourhood assertion is preserved.
\end{corollary}

\begin{proof}
    We give the local argument, taking only one pair if locality is not requested.
    In the local case fix $(u_0,v_0)$ as in Proposition~\ref{prop:four} and take a decreasing countable neighbourhood base at the identity.
    At step $j$ choose the input directions within $1/j$ of $(u_0,v_0)$ in the product metric.
    Passing to a subsequence we may suppose that the balancing factors $k_j\in[h,1/h]$ converge to $k$.
    The resulting input tuples $x^{(j)}$ converge to $(u_0,kv_0)$ and the corresponding isometries $S_j,T_j$ converge strongly to $I$.

    For a nonzero tuple $x$ let $A_x:\ell_2^2(\K)\to X$ send the coordinate vectors to its entries.
    Then $\|A_x\|=M$ in \eqref{eq:error}.
    Pick a unit vector $b$ maximizing $\|A_x b\|$ for the limiting tuple, and put $w_0=A_x b/M$.
    For every sufficiently large $j$, the unit vectors
    $$
        w_j=A_{x^{(j)}} b/\|A_{x^{(j)}} b\|
    $$
    are close to $w_0$, and $\|A_{x^{(j)}} b\|/M_j\to1$.
    Thus in a fixed neighbourhood of $w_0$, every point $w$ and every norming functional $\ell$ of $w$ satisfy
    $$
        \frac{\|F_j(\ell)\|_2}{M_j}
        \ge \frac{\|A_{x^{(j)}} b\|}{M_j}(1-\|w-w_j\|)
        \ge\sqrt{1-\tau}
    $$
    for all large $j$.
    For a single pair use its own maximizing $b$.

    Choose $w$ in this neighbourhood and in $\orb$, avoiding the equalizers of all distinct operators in the countable group generated by the chosen isometries.
    Each equalizer on the sphere is nowhere dense since it is the intersection with a proper closed linear subspace.
    Evaluation at $w$ is now injective on the whole group.
    Choose $L\in G$ with $Lw=v$.
    Conjugate the pairs by $L$ and use \eqref{eq:finite} with $\ell=f\circ L$ before conjugation.
    Since $L$ is fixed, the conjugated pairs still tend strongly to the identity in the local case.
\end{proof}

\begin{corollary}\label{cor:almost}
    If $G$ is almost transitive and the norm is not Hilbertian, there are $b>1$ and $f\in S_{X^*}$ such that for every $N\ge1$ some $S,T\in G$ satisfy
    $$
        |\{f\circ H:H\in\W_n(S,T)\}|\ge b^n\qquad(1\le n\le N).
    $$
\end{corollary}

\begin{proof}
    Use the fixed pair of vectors and angle in \eqref{eq:angle} with both ratios at least $a>1$.
    The finite-dimensional case was excluded in Proposition~\ref{prop:four}.
    Choose $f$ maximizing $\|F(f)\|_2$ and fix $1<b<a^2$.
    Almost transitivity allows both normalized images to approximate their targets arbitrarily closely, so $\varepsilon$ in \eqref{eq:error} can be made arbitrarily small without changing $f$ or the ratios.
    For instance it suffices to take
    $$
        \varepsilon\sum_{j=0}^{N-1}a^j\le a/\sqrt b-1
    $$
    in \eqref{eq:finite}.
\end{proof}

\section{A spectral obstruction}\label{sec:spectrum}

We now give a second consequence of the same two identities.
It will be useful to retain both factors $r,t$ in the calculation.

\begin{proposition}\label{prop:spectrum}
    Assume \eqref{eq:return} with $x,y\ne0$, let $H=\langle S,T\rangle$ and denote its identity by $e$.
    The element
    $$
        h=rt\,e-ct S-cr T+TS
    $$
    is singular in $\ell^1(H)$ and invertible in the reduced group $C^*$-algebra $C^*_r(H)$.
    In particular $H$ is not quasi-Hermitian.
\end{proposition}

\begin{proof}
    The given isometries induce a unital representation $\pi$ of $\ell^1(H)$ by bounded operators.
    In the real case we first extend the isometries complex linearly using the complexification norm
    $$
        \|u+iv\|=\sup_{\phi\in\R}\|u\cos\phi-v\sin\phi\|.
    $$
    We keep the original symbols for the extended isometries.
    Put $w=(rI-cS)^{-1}y$, which exists by the Neumann series and is nonzero.
    The first identity in \eqref{eq:return} gives $x=sSw$.
    Substitution in the second yields
    $$
        T(crI-S)w=t(rI-cS)w.
    $$
    Hence $\pi(h)w=0$.

    In a unitary representation write $U,V$ for the images of $S,T$.
    The image of $h$ factors in the indicated order as
    $$
        \bigl(tI-V(crI-U)(rI-cU)^{-1}\bigr)(rI-cU).
    $$
    For $|\zeta|=1$ we have
    $$
        |r-c\zeta|^2-|cr-\zeta|^2=(r^2-1)(1-c^2)\ge0.
    $$
    Thus $(crI-U)(rI-cU)^{-1}$ is a contraction by continuous functional calculus.
    Both factors are invertible, with the norm of the inverse of the product at most $1/((t-1)(r-|c|))$.
    In the left regular representation this calculation takes place inside $C^*_r(H)$.

    For a discrete quasi-Hermitian group the spectra in the two algebras agree for every finitely supported element, by \cite[Theorem~4.7(ii),(iv)]{SaWi2019}.
    The element $h$ violates this equality at zero.
\end{proof}

This proves Theorem~\ref{th:main} together with Propositions~\ref{prop:four} and~\ref{prop:count}.

\begin{remark}
    There is also a self-adjoint element giving a quantitative gap in spectral radii.
    Put $D=rt+|c|(r+t)+1$ and $b=e-h^*h/D^2$.
    Then $\pi(b)w=w$, whereas every unitary representation $\rho$ satisfies
    $$
        0\le \rho(b)\le
        \left(1-\frac{(t-1)^2(r-|c|)^2}{D^2}\right)I.
    $$
    Indeed $\|\rho(h)\|\le D$ and the inverse bound gives the other inequality.
    This comparison uses no compatibility between $\pi$ and the involution.
\end{remark}

\section{An estimate on \texorpdfstring{$L^p$}{Lp}}\label{sec:lp}

Gardella and Thiel \cite[Theorem~2.30]{GaTh2015} compare universal group algebra norms as the exponent moves towards two.
Here we need an upper bound away from two in terms of the size of the support.
A matrix over a group algebra can have many cancellations when it is raised to a power.
The next estimate depends only on the group elements still present after collecting the coefficients.
We use counting measure on the $d$ coordinates of $\ell^p_d(L^p[0,1])$.

\begin{lemma}\label{lem:interp}
    Let $1\le p<\infty$, $p\ne2$, and let $H$ act by surjective linear isometries $\pi$ on $L^p[0,1]$.
    Let $F\subset H$ be finite of cardinality $m\ge1$ and let $C_g$ be scalar $d$ by $d$ matrices.
    Suppose that
    $$
        \left\|\sum_{g\in F} C_g\otimes\rho(g)\right\|\le1
    $$
    on the Hilbert direct sum of $d$ copies of the representation space for every unitary representation $\rho$ of $H$.
    Then
    \begin{equation}\label{eq:interp}
        \left\|\sum_{g\in F} C_g\otimes\pi(g)\right\|_{\ell^p_d(L^p)\to\ell^p_d(L^p)}
        \le (dm)^{|1/p-1/2|}.
    \end{equation}
\end{lemma}

\begin{proof}
    Take the left regular representation of the discrete group $H$.
    Apply the contraction and its adjoint to vectors having the point mass at the identity in one coordinate and zeros elsewhere.
    Orthogonality gives
    $$
        \sum_{g,i}|C_g(i,j)|^2\le1\quad\text{for each }j,
        \qquad
        \sum_{g,j}|C_g(i,j)|^2\le1\quad\text{for each }i.
    $$
    Each corresponding sum of absolute values is at most $\sqrt{dm}$.
    The column estimate proves \eqref{eq:interp} for $p=1$.

    For $1<p<\infty$ use the Banach--Lamperti theorem
    \cite[Theorem~3.1]{La1958}, \cite[Theorem~2.16]{BaFuGeMo2006}.
    In terms of the automorphism $\sigma_g$ of the measure algebra and its action on measurable functions we can write
    $$
        \pi(g)u=\omega_g\Delta_g^{1/p}\sigma_g u,\qquad
        |\omega_g|=1,\quad \Delta_g>0,\quad
        \int\Delta_g\,\sigma_g v=\int v\quad(v\ge0).
    $$
    Surjectivity gives full support of $\pi(g)1$.
    Its value determines $\omega_g$ and $\Delta_g$, after which indicators determine $\sigma_g$.
    Uniqueness gives $\sigma_{gh}=\sigma_g\sigma_h$ and
    $$
        \omega_{gh}=\omega_g\,\sigma_g\omega_h,\qquad
        \Delta_{gh}=\Delta_g\,\sigma_g\Delta_h .
    $$
    For real scalars the same formulas give a complex linear isometric action, which we can restrict back at the end.

    For $0\le\Re z\le1$ set
    $$
        \pi_z(g)u=\omega_g\Delta_g^z\sigma_g u,\qquad
        B_z=\sum_{g\in F}C_g\otimes\pi_z(g).
    $$
    The cocycle identities give a representation by surjective isometries on $L^{1/\Re z}$, with the exponent $\infty$ when $\Re z=0$.
    On the middle line the representation is unitary, so $\|B_z\|\le1$.
    On the outer lines the row and column estimates give $\|B_z\|\le\sqrt{dm}$ on the corresponding direct sums.

    For completeness let $u,v$ be simple functions of norm one in $L^p$ and $L^{p'}$ on the disjoint union of $d$ copies of the interval, with $1/p+1/p'=1$.
    Use the bilinear pairing and put
    $$
        u_z=\operatorname{sgn}(u)|u|^{pz},\qquad
        v_z=\operatorname{sgn}(v)|v|^{p'(1-z)},
    $$
    keeping the phases fixed and putting zero on the zero sets.
    Their norms in the respective spaces of exponents $1/\Re z$ and $1/(1-\Re z)$ are at most one.
    The function $z\mapsto\int (B_z u_z)v_z$ is bounded and continuous on the strip and analytic inside.
    Indeed each term in the integrand is bounded by a constant times $1+\Delta_g$, which is integrable.
    Apply the three-lines theorem between $0$ and $1/2$ if $p>2$, and between $1/2$ and $1$ if $p<2$.
    Evaluation at $1/p$ and density give \eqref{eq:interp}.
\end{proof}

We apply the lemma to powers of one matrix.
The use of all powers removes the extra factor $d$ in \eqref{eq:interp}.

\begin{proposition}\label{prop:lp}
    In the notation of Section~\ref{sec:count} let $X=L^p[0,1]$, $1\le p<\infty$, $p\ne2$, and suppose that $e_i=0$ for every $i$.
    With $\delta_p=|1/p-1/2|$ we have
    $$
        |\W_n|\ge a^{n/\delta_p}\quad(n\ge1),\qquad a\le d^{\delta_p}.
    $$
    If $a=d^{\delta_p}$, all distinct positive words represent distinct operators, even across different lengths.
\end{proposition}

\begin{proof}
    In the group algebra of $H=\langle U_1,\ldots,U_d\rangle$ form the matrix
    $$
        B=\diag\big((a/r_i)U_i\big)_{i=1}^d R,\qquad
        B^n=\sum_{g\in\W_n} C_g g .
    $$
    In each unitary representation the diagonal factor and the scalar matrix are contractions.
    Hence $B^n$ satisfies the hypothesis of Lemma~\ref{lem:interp}.
    In the given action on $\ell_d^p(X)$ we have $Bx=ax$.
    Since $x\ne0$, it follows that
    $$
        a^n\le (d|\W_n|)^{\delta_p}.
    $$
    Replace $n$ by $nk$ and use $|\W_{nk}|\le|\W_n|^k$.
    Taking $k$-th roots and letting $k$ tend to infinity proves the lower bound.
    The upper bound on $a$ follows from $|\W_n|\le d^n$.

    At the endpoint there are no collisions at any fixed length.
    If words $u,v$ of different lengths represent the same element, say $|u|<|v|$, let $b$ be a letter different from the $(|u|+1)$-st letter of $v$.
    Then $ubv$ and $vbu$ are distinct words of equal length representing the same element, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:lp}]
    The estimate and the freeness assertion follow from Proposition~\ref{prop:lp} with $d=2$.
    For sharpness take the rotation in \eqref{eq:return} with $c=s=1/\sqrt2$.
    More generally the construction works for any unitary or real orthogonal matrix $R$ all of whose entries have modulus $d^{-1/2}$.
    Such a matrix exists in every complex dimension by the discrete Fourier transform.

    Let $I$ be an interval in $[0,1]$ and $E$ a subinterval with $0<|E|<|I|$.
    Split $E$ into $d$ intervals $E_j$ of equal length and put
    $$
        u_j=|E_j|^{-1/p}\mathbf1_{E_j},\qquad u=(u_j)_{j=1}^d,
        \qquad a=d^{\delta_p}.
    $$
    If $p<2$, take $x=u$.
    Each $(Rx)_i$ has norm $d^{1/p-1/2}=a$ and constant modulus on $E$.
    Choose $U_i$ sending $(Rx)_i/a$ to $u_i$.
    If $p>2$, take $x=aR^*u$.
    Each $x_i$ has norm $a d^{1/p-1/2}=1$ and constant modulus on $E$.
    Since $Rx=au$, it suffices to send $u_i$ to $x_i$.

    In both cases the two unit functions have constant positive modulus on their respective supports.
    A piecewise affine bijection of $I$ modulo null sets maps the target support onto the source support with constant absolute slope and maps their complements in $I$ onto each other.
    Both complements have positive measure.
    Composition with the bijection, multiplication by the absolute slope to the power $1/p$ and a pointwise phase adjustment give the required surjective isometry.
    Use the identity outside $I$.
    Then for each $f\in L^p$ we have
    $$
        \|U_i f-f\|_p\le 2\|\mathbf1_I f\|_p.
    $$
    Taking $|I|$ sufficiently small proves the strong neighbourhood assertion.
\end{proof}

Near the maximal amplification even an approximate solution rules out short positive relations.
Almost transitivity supplies the required approximations.

\begin{corollary}\label{cor:free}
    Let $G$ act almost transitively by surjective linear isometries on $L^p[0,1]$ over either scalar field, where $1\le p<\infty$ and $p\ne2$.
    For every $d\ge2$ and $N\ge1$ there are $d$ members of $G$ for which all distinct words of length at most $N$ in these letters, using no inverses and including the empty word, represent distinct operators.
\end{corollary}

\begin{proof}
    We can increase $d$ to a power of two and then discard extra letters.
    Tensor powers of the rotation used in Theorem~\ref{th:lp} give a real orthogonal matrix $R$ with all entries of modulus $d^{-1/2}$.
    Take $x$ and $a=d^{\delta_p}$ from the proof of that theorem.
    For $U_i\in G$ put
    $$
        B=\diag(U_i)R,\qquad
        \eta=\frac{\|Bx-ax\|}{a\|x\|},
    $$
    using the norm of $\ell^p_d(L^p)$.
    Since $\|(Rx)_i\|_p=a$ and $\|x_i\|_p=1$, almost transitivity makes $\eta$ arbitrarily small.
    Comparing the $\ell^p_d$ and $\ell^2_d$ norms pointwise gives $\|R\|_{\ell^p_d\to\ell^p_d}\le d^{\delta_p}$, so $\|B\|\le a$.
    Telescoping the powers of $B/a$ gives $\|(B/a)^l x-x\|\le l\eta\|x\|$.

    Set $L=2N$ and $k=\lceil 2d^L\log d\rceil$.
    Choose the $U_i$ with
    $$
        \eta<\frac{1-d^{-\delta_p}}{Lk}.
    $$
    A collision at a fixed length $1\le n\le L$ would give $|\W_{nk}|\le(d^n-1)^k$.
    Lemma~\ref{lem:interp} applied to $B^{nk}$ would then imply
    $$
        1-nk\eta\le \|(B/a)^{nk}\|
        \le \bigl(d(1-d^{-n})^k\bigr)^{\delta_p}
        \le d^{-\delta_p},
    $$
    a contradiction, where we used $(1-d^{-n})^k\le\exp(-k d^{-n})$.
    A collision of unequal lengths at most $N$ would yield one of equal lengths at most $2N$ by the construction with $ubv$ and $vbu$ in Proposition~\ref{prop:lp}.
\end{proof}

Even this conclusion for every finite range of lengths need not yield one pair of exponential growth.

\begin{example}\label{ex:finite}
    On complex $L^4[0,1]$ there is a countable almost transitive group $G$ of surjective linear isometries in which every finitely generated subgroup is finite.
    For each $N$ some pair in $G$ separates all positive words of lengths at most $N$.
\end{example}

\begin{proof}
    By the construction of Giordano and Pestov \cite[proof of Theorem~6.6, p.~30]{GiPe2006}, on an isomorphic nonatomic probability space the full isometry group has a strongly dense increasing union of groups of the following form.
    At level $n$ one uses permutations of the binary cylinders of length $n$ acting with the Radon--Nikodym weights, together with circle-valued multipliers constant on those cylinders.
    Restrict the multipliers at level $n$ to the $n!$-th roots of unity.
    This gives nested finite groups whose union $G$ is still dense, since each fixed cylinder multiplier can be approximated uniformly at later levels.

    The orbit of $1$ under the full group is dense.
    Indeed it contains every unit step function $f$ that is nonzero almost everywhere, by the isometry
    $$
        u\mapsto f\cdot(u\circ\varphi),\qquad
        \varphi(t)=\int_0^t |f(s)|^4\,ds.
    $$
    Such functions are dense in the sphere.
    Density passes to the orbit under $G$, and one dense orbit of an isometric group action implies density of every orbit by applying inverses.

    Apply Corollary~\ref{cor:free} with $d=2$ to this group.
    Each pair it provides lies in one of the finite groups.
\end{proof}

\end{document}